\documentclass[11pt]{article}
\usepackage{microtype}
\usepackage[hmargin=1in,vmargin=.92in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\NN}{\mathbb Z_{\ge0}}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\qt}[1]{[#1]_q}
\newcommand{\CP}{\mathcal P}
\newcommand{\CJ}{\mathcal J}
\newcommand{\CB}{\mathcal B}
\DeclareMathOperator{\Spec}{Spec}
\title{Coefficientwise log-concavity of the\\ \(q\)-analogue of the \(m\)-Narayana numbers}
\author{Harrison Green\thanks{\href{mailto:green989@purdue.edu}{\texttt{green989@purdue.edu}}}\\[2pt]\small Purdue University}
\date{20 December 2026}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\number#1}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove Conjecture 2 of Rodelet--Causse and Tevlin: for each fixed row \(n,m\), the unshifted \(q\)-analogue of the \(m\)-Narayana numbers is coefficientwise log-concave. We express its Tur\'an determinant as the Hilbert series of a finite-dimensional quotient of a graded module. The main ingredients are a residue-tail comparison for a rational product, a telescoping identity that supplies cyclotomic divisors with nonnegative quotients, and a single homogeneous operator that handles the remaining poles simultaneously.
\end{abstract}

\section{Statement and reduction}
Write \(P_j=\prod_{i=1}^j(1-q^i)\), with \(P_0=1\), and \(\qt j=(1-q^j)/(1-q)\) for \(j\ge1\). The polynomials of \cite[Eq.~(87)]{RCT} are
\[
N^{(m)}_{n,k}(q)=
 \frac{P_{2m}P_nP_{n-m}}{P_mP_kP_{m+k}P_{n-m-k}P_{n-k}}
 \qquad(0\le m\le n,\ 0\le k\le n-m).
\]
\begin{thm}\label{thm:main}
For every \(0\le m\le n\) and \(1\le k<n-m\),
\[
 \bigl(N^{(m)}_{n,k}(q)\bigr)^2-
 N^{(m)}_{n,k-1}(q)N^{(m)}_{n,k+1}(q)\in\NN[q].
\]
\end{thm}

For comparison, Tevlin \cite[Section~6, Corollary~2]{Tevlin} recovers Krattenthaler and Wachs's coefficientwise unimodality along these rows and proves the corresponding statement for the dual family. That result compares consecutive row entries by subtraction. Theorem~\ref{thm:main} instead compares the square of a row entry with the product of its two neighbors.

Set \(a=k\), \(b=n-m-k\), and \(N=N^{(m)}_{n,k}(q)\). Symmetry allows us to take \(1\le a\le b\). Use four labelled lengths \(A=a,B=b,C=m+a,D=m+b\), retaining labels even for equal lengths. Define
\[
 \CP=\prod_{x=A,B,C,D}\qt{x+1},\qquad
 \CJ=\prod_{x=A,B,C,D}\qt x,\qquad
 F=\CP-\CJ,\qquad Q=\frac{N^2}{\CP}.
\]
Here and below, a label in a numerical expression denotes its length. Taking ratios of consecutive \(N^{(m)}_{n,k}\) shows that the Tur\'an determinant is \(QF\): the product of the ratios for \(k-1\) and \(k+1\) to the term at \(k\) is \(\CJ/\CP\). Neither positivity of \(Q\) nor removal of its poles by a single product with a positive quotient of \(F\) is assumed.

\section{Euler exponents and residue tails}\label{sec:tails}
Write \(Q=\prod_{j\ge1}(1-q^j)^{E_j}\). For each negative copy in the Euler product we speak of a \emph{weight}, and for each positive copy, a \emph{degree}. The following lists, with overlaps allowed, follow by cancelling the factorials in \(Q\). Intervals are inclusive, reversed intervals are empty, and a superscript \({\times 2}\) denotes two copies.
\[
\begin{array}{c|ll}
 & \text{weights} & \text{degrees}\\ \hline
 & [2,m]^{\times2} & [m+2,2m]^{\times2}\\
 z=0,m & [z+2,z+a]^{\times2},\ \{z+a+1\}
       & \{z+b+1\},\ [z+b+2,z+b+a]^{\times2}
\end{array}
\]
In the second line there is a block for each of \(z=0\) and \(z=m\), even when \(m=0\). The two lists have the same size. For \(t\ge2\) and \(j\ge t\) put
\[
 \tau_t(j)=\sum_{\ell\ge j,\;\ell\equiv j\ (t)}E_\ell .
\]
We will show that the only possibly negative tail for each \(t\) is the one beginning at \(t\) itself.

\begin{lem}\label{lem:sign}
No negative \(E_j\) occurs after a strictly positive \(E_i\).
\end{lem}
\begin{proof}
If \(m\ge a+1\), the doubled degrees starting at \(m+2\) cover the shifted core weights (the block \(z=m\)). Through \(m\) the unshifted long degrees are covered by the doubled weights \([2,m]\); above \(m\) the uncancelled weights are absent. If \(m\le a\), first cancel all doubled degrees \([m+2,2m]\) into the shifted weights. The unshifted long degrees start at \(b+1\ge a+1\), where the remaining sign may go either way. Strictly above their start, they cover any remaining weights through \(m+a+1\), since \(b+a\ge m+a+1\) if \(b>m\). In the only other case \(b=a=m\), they reach \(m+a\) and the shifted first degree \(m+b+1\) covers the terminal weight. No positive entry can precede \(b+1\) in this case.
\end{proof}

\begin{lem}\label{lem:nonzero}
For all \(1\le r<t\), \(\tau_t(t+r)\ge0\). Consequently \(\tau_t(j)\ge0\) for all \(j\ge t\) not divisible by \(t\).
\end{lem}
\begin{proof}
Set \(L(x)=\max(0,\lfloor(x-r)/t\rfloor)\), which counts positions in the residue starting at \(t+r\). By the Euler lists the initial tail is
\begin{equation}\label{eq:floor}
\Delta=2\{L(2m)-L(m)+L(a+b)+L(m+a+b)\}
 -\sum_{x\in\{a,b,m+a,m+b\}}\{L(x)+L(x+1)\},
\end{equation}
with repetitions included. We show \(\Delta\ge0\), keeping track of clipping at zero.

\paragraph{All three parameters at least \(r\).}
Let \(X,Y,Z\) be the residues of \(m-r,a-r,b-r\), respectively, choosing the end labels so that \(Y\le Z\). Put
\[
 V_{IJ}=\left\lfloor\frac{I+J+r}{t}\right\rfloor,\quad
 T_{IJ}=(I+J+r)\bmod t,\quad
 H_0=V_{XX}+V_{YZ}-V_{XY},\quad
 J_0=\left\lfloor\frac{T_{XZ}+Y+r}{t}\right\rfloor .
\]
Expanding \eqref{eq:floor} gives
\[
 \Delta=2(H_0+J_0)-e,
\]
where \(e\) counts, with multiplicity, the entries equal to \(t-1\) among \(Y,Z,T_{XY},T_{XZ}\). If \(X\le Z\), then \(V_{YZ}\ge V_{XY}\); otherwise \(V_{XX}\ge V_{XY}\). Thus \(H_0\ge0\).

An endpoint at \(T_{XZ}\) makes \(J_0\ge1\). If \(Z=t-1\) and \(H_0=0\), then \(V_{XX}=0\) implies \(X+r<t\), and \(V_{YZ}=V_{XY}=1\), giving \(J_0\ge1\) since \(T_{XZ}=X+r-1\). To justify the forced equalities: \(V_{YZ}\ge1\); if \(V_{XX}\ge1\), equality would require \(V_{XY}=2,V_{YZ}=1,V_{XX}=1\). But \(V_{XY}=2\) forces both \(X+r\ge t+1\) and \(Y+r\ge t+1\), hence \(V_{YZ}=2\). An endpoint at \(Y\) implies an endpoint at \(Z\). If \(T_{XY}=t-1\) with \(V_{XY}=0\), then \(X+Y+r=t-1\); \(H_0=0\) would force \(V_{XX}=V_{YZ}=0\), so \(Z\le X\le Y\) and all three are equal, giving the endpoint at \(T_{XZ}\) too. If \(T_{XY}=t-1\) with \(V_{XY}=1\), then \(X+Y+r=2t-1\), and \(V_{XX},V_{YZ}\ge1\), so \(H_0\ge1\). The value \(V_{XY}=2\) cannot give an endpoint, by the ranges. This pays for one or two endpoints. Three endpoints imply all four: the two \(T\) endpoints force \(Y=Z\), and the two \(Y,Z\) endpoints force \(T_{XY}=T_{XZ}\). In that case \(Y=Z=t-1\), \(X+r=t\), \(V_{XX}=V_{XY}=1\), and \(V_{YZ},J_0\ge1\). This pays for all four.

\paragraph{\(m<r\le a\le b\).}
Now \(L(m)=L(2m)=0\). Using \(Y=(a-r)\bmod t\) and \(Z=(b-r)\bmod t\), cancellation of integer parts reduces the inequality to \(2(V+V_m)\ge I(Y)+I(Z)\), where
\[
 V_h=\left\lfloor (Y+Z+r+h)/t\right\rfloor,\quad V=V_0,\qquad
 I(X)=\ind{X=t-1}+\left\lfloor (X+m)/t\right\rfloor+\left\lfloor (X+m+1)/t\right\rfloor .
\]
Both \(V,V_m\) dominate each of the two floors for each \(X\). If \(m=0\), \(I(X)=2\ind{X=t-1}\), and any endpoint gives \(V=V_m\ge1\). If \(m\ge1\) and both endpoints occur, \(r\ge2\) gives \(V,V_m\ge2\). If \(m\ge1\) and only \(Y\) is an endpoint, \(V,V_m\ge1\); a sum of at least 3 suffices since the right side is at most 5. Otherwise both are 1, which gives \(Z+r+m\le t\), so \(I(Z)=0\) and \(I(Y)=3\). The case with only \(Z\) an endpoint is symmetric.

\paragraph{\(a,b<r\).}
If \(m<r\), all negative terms vanish. Otherwise let \(X=(m-r)\bmod t\), \(U_0=\lfloor(2X+r)/t\rfloor\), \(J_w=\lfloor(X+w)/t\rfloor\). The inequality reduces to \(2U_0+2J_{a+b}\ge J_a+J_{a+1}+J_b+J_{b+1}\). Each term on the right is at most 1 and at most \(J_{a+b}\). If \(U_0=0\), \(X+r<t\) and all four terms on the right vanish; otherwise the bound follows immediately, splitting on \(J_{a+b}=0\).

\paragraph{\(a<r\le b\).}
If \(m<r\), with \(Z=(b-r)\bmod t\) and \(J_w=\lfloor(Z+w)/t\rfloor\), the inequality becomes
\(2J_a+2J_{m+a}\ge J_1+J_m+J_{m+1}\), by cancellation, which holds since \(a\ge1\). Otherwise set \(X=(m-r)\bmod t\), \(T=(X+Z+r)\bmod t\), \(U_0=\lfloor(2X+r)/t\rfloor\), and \(J_w^V=\lfloor(V+w)/t\rfloor\). Cancellation gives
\[
 \Delta=2U_0+2J_a^Z+2J_a^T-J_a^X-J_{a+1}^X-J_1^Z-\ind{T=t-1}.
\]
The \(Z,T\) terms cover their respective subtractions. If \(U_0=0\), \(X+r<t\), so both \(X\) subtractions vanish. If \(U_0>0\), both are at most 1.

These cases exhaust the possibilities. By Lemma~\ref{lem:sign}, deleting initial positions only drops negative entries until the cut, after which the tail consists entirely of nonnegative entries.
\end{proof}

\section{Poles and the first-position deficit}\label{sec:poles}
Let \(o_t\) denote the pole order of \(Q\) at a primitive \(t\)-th root of unity, or 0 if it has no pole there. The signed order at such a root is exactly \(\tau_t(t)\). There is no pole at 1, since the Euler lists have equal size, and no other finite poles. In the following classification, \(u,x,y\) are the least residues of \(m,a,b\) modulo \(t\).

\begin{lem}\label{lem:poles}
For \(u=0\), the only poles have order 2 and occur when
\(\{x,y\}=\{0,t-1\}\). For \(2u\ge t\) there are no poles. For \(0<2u<t\), count the occurrences of the following two patterns and their swaps in \(x,y\):
\[
 (x,y)\in\{(t-1,0),(t-1,t-u)\},\qquad (x,y)=(t-1-u,0).
\]
The count is \(o_t\); the only overlap is \(u=1,x=y=t-1\), giving order 2.
\end{lem}
\begin{proof}
Let \(p\) count the residues \(x,y,u+x,u+y\) congruent to \(-1\) modulo \(t\), and let \(V\) be the cyclotomic order of \(N\). The factorials give
\[
 V=\left\lfloor\frac{2u}{t}\right\rfloor+
 \left\lfloor\frac{u+x+y}{t}\right\rfloor+
 \left\lfloor\frac{x+y}{t}\right\rfloor-
 \left\lfloor\frac{u+x}{t}\right\rfloor-
 \left\lfloor\frac{u+y}{t}\right\rfloor .
\]
We need \(o_t=\max(0,p-2V)\). If \(p=0\) there is no pole since \(N\) is polynomial \cite[Prop.~15]{RCT}. For \(u=0\), when \(x=t-1\), the value of \(V\) is 0 if \(y=0\) and 2 otherwise; the other end is symmetric. For \(u>0\), \(p\le2\), so only \(V=0\) matters. With \(\epsilon=\lfloor 2u/t\rfloor\), when \(x=t-1\) we have
\[
 V=\epsilon+\ind{y\ge1}-\ind{u+y=t}.
\]
When \(x=t-1-u\), we have
\[
 V=\epsilon+\ind{y\ge1}+\ind{y\ge u+1}-\ind{y\ge t-u}.
\]
In this second display, if \(\epsilon=0\), then \(u+1\le t-u\); if \(\epsilon=1\), the subtracted indicator is bounded by \(\ind{y\ge1}\). The zero cases and their overlaps are precisely as stated.
\end{proof}

\begin{lem}\label{lem:first}
If \(o_t>0\), then \(E_t\le-o_t\). In particular, \(\tau_t(j)\ge0\) for every \(j>t\) that is a multiple of \(t\).
\end{lem}
\begin{proof}
If \(t\le m,b\), the two Catalan weights give \(E_t\le-2\), as all degrees are larger than \(t\). If \(b<t\le m\), both end residues are the positive integers \(a,b\); Lemma~\ref{lem:poles} forces \(b=t-1\), \(a=t-u\), with \(u>0\). The first unshifted long degree at \(t\) uses at most one of the two Catalan weights there; at the double overlap \(a=b=t-1\) there is also the single weight \(a+1=t\).

If \(t>m\), a pole requires \(2m<t\), so the Catalan blocks are absent at \(t\). When \(t\le a\), the unshifted core gives two weights there and no degree. If \(a<t\le b\), no degree occurs at \(t\); for \(m=0\) the pole forces \(a=t-1\), and the two core endpoints are both at \(t\). For \(m>0\), a plus factor at the shorter end requires \(a=t-1\) or \(a=t-1-m\). In the first case there is the unshifted endpoint and there are shifted core weights at \(t\); in the second there is a shifted endpoint, and the pole is simple. If no plus factor is at the shorter end, the pole list forces \(a=t-m\); the doubled shifted core weights occur at \(m+a=t\). Finally if \(t>m,b\), the only possible pattern again has \(b=t-1\), \(a=t-m\) with \(m>0\). The first unshifted long degree contributes 1 against two shifted weights at \(t\); at the double overlap an additional single weight occurs at \(a+1=t\).

Thus if \(\tau_t(t)=-o_t<0\), then \(\tau_t(2t)=\tau_t(t)-E_t\ge0\); if \(\tau_t(t)\ge0\), there is no deficit initially. Lemma~\ref{lem:sign} gives the higher-tail assertion in either case.
\end{proof}

\section{Nonnegative divisions by telescoping}\label{sec:providers}
For an order \(t\), a label \(x\) supplies a \emph{plus} factor \(\qt t\) if \(t\mid x+1\) and a \emph{plain} factor if \(t\mid x\). Whenever \(t\mid j\), \(\qt j/\qt t\in\NN[q]\). Lemma~\ref{lem:poles} ensures that each pole has a plus label and a distinct plain label. For example, in the pattern \((t-1,t-u)\), the first unshifted end is plus and the other shifted end is plain.

The double poles are exactly the \(t\ge2\) dividing one of
\[
 d=\gcd(m,a,b+1),\qquad e=\gcd(m,b,a+1),\qquad
 f=\gcd(m-1,a+1,b+1),
\]
with \(t=2\) excluded for \(f\). The gcd is taken nonnegative. Retain only \(d,e\ge2\) and \(f\ge3\); call these the retained groups. They are pairwise coprime, since a common divisor would divide consecutive integers. The plus pairs for \(d,e,f\) are \(BD,AC,AB\), respectively, and their plain pairs are the complementary pairs. Put \(H=\prod_g\qt g\) over the retained groups. The poles of \(QH\), if any, are all simple. Call their orders \emph{residual}.

For a permutation of the four labels use
\begin{equation}\label{eq:tel}
 F=\sum_{\text{pivots }x}q^x
       \prod_{z\text{ before }x}\qt{z+1}
       \prod_{z\text{ after }x}\qt{z}.
\end{equation}
This follows by replacing the four plain factors by plus factors one at a time and using \(\qt{x+1}-\qt{x}=q^x\). Each pivot has three factors available. To divide by several \(\qt{g}\) with a nonnegative quotient, it suffices to assign each requested factor to a different eligible label for every pivot.

\begin{lem}\label{lem:providers}
The quotient \(U=F/H\) belongs to \(\NN[q]\), and for every residual \(t\), \(U/\qt t\) is a polynomial. If at most two groups are retained, \(U/\qt t\in\NN[q]\). If three are retained, then \(\qt{s}U/\qt t\in\NN[q]\) for every positive \(s\) in the additive semigroup generated by \(d,e,f\).
\end{lem}
\begin{proof}
An individual requirement with a plus label \(i\) and plain label \(j\) is met by any order putting \(i\) before \(j\). With one group plus such an extra requirement, if \(i,j\) are on opposite group sides, order \(i\) before \(j\) and order the other plus label before the other plain label, serving the two requirements from disjoint pairs. If both are on the plus side put \(i,j\) first, and if both are on the plain side put \(i,j\) last. If instead the group is needed twice, place its two plus labels first.

For two groups relabel so the first plus pair is \(AB\). The second is \(CD\) (opposite) or \(AC\) (crossing). The tables below give a valid order for the two groups and an extra requirement with plus label specified by the row and plain label by the column:
\[
\begin{array}{c|cccc}
 \mathrm{Opp.}&A&B&C&D\\\hline
 A&-&CABD&ACBD&ACBD\\
 B&CBAD&-&ADBC&ACBD\\
 C&CADB&CADB&-&ACDB\\
 D&CBDA&CADB&ADCB&-
\end{array}\quad
\begin{array}{c|cccc}
 \mathrm{Cross.}&A&B&C&D\\\hline
 A&-&ABCD&ABCD&ABCD\\
 B&BACD&-&ABCD&ABCD\\
 C&BCAD&ACBD&-&ABCD\\
 D&BCDA&ACDB&ABDC&-
\end{array}
\]
Each entry can be verified by testing the six bijections between the three nonpivot labels and the three requirements, for each of its four pivots. To duplicate the first or the second group instead, use \(ACBD,CADB\), respectively, in the opposite case, and \(ABCD\) for both in the crossing case. For three groups the plus sets normalize to \(AB,CD,AC\); \(ACBD\) works for these three requirements.

The orders first give \(U\in\NN[q]\) (with two groups one may discard a requirement from the table). For at most two groups, an originally simple residual order is handled by the extra plus/plain requirement. An originally double order divides a retained group, whose duplicated requirement pays for the order, since \(\qt g/\qt t\in\NN[q]\) if \(t\mid g\). For three groups one may cancel any one factor \(\qt g\) in \(H\) and use the two-group result with the remaining two requirements and \(t\). This gives \(\qt g U/\qt t\in\NN[q]\) for each \(g=d,e,f\); if the group needed for a double order was cancelled, the order can itself be served by a plus/plain pair. Two different such \(\qt g\)'s are coprime, so \(U/\qt t\) is polynomial. Iterating \(\qt{h+j}=\qt h+q^h\qt j\) proves the semigroup assertion.
\end{proof}

\section{A graded quotient that absorbs the poles}\label{sec:module}
We now give the step that converts the preceding arithmetic into positivity. A degree is called \emph{accessible} at a point of a positively graded affine scheme if some homogeneous element of that degree is nonzero there. For specified homogeneous generators, every sum of degrees of generators nonzero at the point is accessible.

\paragraph{Why the common shift is needed.}
Take \((m,a,b)=(6,9,14)\). Then \((d,e,f)=(3,2,5)\), and \(t=15\) is a residual order: in Lemma~\ref{lem:poles} the residues are \((u,x,y)=(6,9,14)\), and none of \(d,e,f\) is divisible by \(15\). For the divided polynomial, exact multiplication and division of the brackets give
\[
 \frac{U}{\qt{15}}=
 \frac{\qt{10}\qt{15}\qt{16}\qt{21}-\qt9\qt{14}\qt{15}\qt{20}}
      {\qt3\qt2\qt5\qt{15}}
 = q^9-q^{10}+q^{11}+V(q),
\]
where \(V(q)=\sum_{j\in S_1}q^j+2\sum_{j\in S_2}q^j\), with
\[
 S_1=\{23,25,27,28,30,31,34,35,37\},\qquad
 S_2=\{14,17,19,20,22,24,26,29,32\}.
\]
Thus the coefficient of \(q^{10}\) rules out \(s=1\) in this case. But \(s=m+1=7\) works at this order: multiplying the first three terms by \(\qt7\) gives \(q^9+\sum_{j=11}^{15}q^j+q^{17}\), and \(\qt7 V(q)\) already has nonnegative coefficients. Section~\ref{sec:shift} shows that the same choice of \(s\) works simultaneously at all residual orders in the three-group case.

\begin{lem}\label{lem:module}
Suppose \(s\ge1\) satisfies \(\qt s U/\qt t\in\NN[q]\) for every residual \(t\). If \(s>1\), suppose also that, for each residual \(t\), \(r=s\bmod t\) is nonzero and
\[
 \tau_t(t+r)>0,\qquad
 \tau_t\bigl(\max(t+r,s)\bigr)>0 .
\]
Then \(QHU\in\NN[q]\).
\end{lem}
\begin{proof}
Use the lists of weights and degrees for \(Q\), and append a weight 1 and a degree \(g\) for each \(\qt g\) in \(H\). We call these the original weights and degrees for this construction. For every residual \(t\), also append a variable \(x_t\) of weight \(t\) and a labelled degree \(t\). These added pairs cancel in the Hilbert series. Let \(\CB\) be the complex polynomial ring in the variables of all the weights, with the indicated grading. Let \(M\) be the free graded \(\CB\)-module having one basis element \(v_i\) of degree \(w_i\) per exponent of \(U\), counting multiplicities. The number of listed degrees is the number of variables in \(\CB\).

\paragraph{A single operator of degree \(s\).}
For each residual \(t\), divisibility by \(\qt t\) means that the \(w_i\)'s have the same count in every residue modulo \(t\) (reduce \(U\) modulo \(1-q^t\)). The coefficient of \(q^j\) in \(\qt{s}U/\qt t=(1-q^s)U/(1-q^t)\) is the difference between the count in residue \(j\) up to \(j\) and the count in residue \(j-s\) up to \(j-s\). Nonnegativity therefore lets us match equal ranks, in increasing order, from each residue to its translate by \(s\), obtaining a permutation \(\sigma_t\) with \(w_{\sigma_t i}\le w_i+s\). Define
\[
 T_t v_i=x_t^{(w_i+s-w_{\sigma_t i})/t}v_{\sigma_t i}.
\]
It is homogeneous of degree \(s\) and is invertible wherever \(x_t\ne0\). Set \(T=\sum_t\lambda_t T_t\) for generic complex scalars \(\lambda_t\), and use the commutative graded algebra \(R=\CB[T]\) acting on \(M\). If there are no residual orders take \(R=\CB\) and \(T=0\). No commutativity of the individual \(T_t\)'s is required. Cayley--Hamilton makes \(R\) finite over \(\CB\), and \(M\) is faithful by construction. After specializing the base variables to zero, the matrix for \(T\) is nilpotent: every surviving entry strictly increases the degree of a basis element, since \(s>0\). Write \(\mathfrak m_{\CB}\) for the ideal of the base origin and \(\rho=\operatorname{rank}_{\CB}M\). The characteristic polynomial specializes to \(X^\rho\), so Cayley--Hamilton gives \(T^\rho\in\mathfrak m_{\CB}R\). Thus \(T\) vanishes at every point over the base origin. Since \(R\) is generated over \(\CB\) by \(T\), the fiber has just one point.

\paragraph{Counting available equations.}
Stratify \(\Spec R\) by the set of nonzero base variables and by whether \(T\) is zero there. If the set of nonzero base variables has size \(h\), each such stratum has dimension at most \(h\), since \(R\) is finite over \(\CB\). Consider a nonempty support, and let \(t\) be its smallest active base weight, including the appended variables. If \(t=1\), every degree is accessible and there are at least \(h\) of them. Otherwise, in each residue, consider the smallest integer \(j\ge t\) in the semigroup of active base weights, if one exists. All subsequent positions of that residue are accessible, since \(t\) itself is active. All active original weights are counted in these tails, and the tails' degree counts minus weight counts are bounded below by the original \(\tau_t(j)\), as \(H\) only adds degrees at positions \(\ge t\). By Lemmas~\ref{lem:nonzero} and \ref{lem:first} a deficit is possible only at \(j=t\); its size after including \(H\) is at most 1, and occurs only at a residual \(t\). Each active appended variable uses its own labelled appended degree. Thus \(h\) degrees are accessible unless there is a one-unit deficit at a residual \(t\), in which case at least \(h-1\) are accessible.

If \(x_t=0\) at this residual minimum, its labelled degree \(t\) is still accessible via an active weight \(t\), and is not already counted; it makes up the deficit. If \(x_t\ne0\) and \(T=0\), the base coordinates lie in the zero set of \(\det T\), by the characteristic equation. On each coordinate torus with \(x_t\) active, this determinant is not identically zero for generic \(\lambda\): as a polynomial in the scalars and coordinates it is already nonzero upon taking only \(\lambda_t=1\) and the other scalars zero. There are finitely many tori, so the generic choice works for all of them. This argument does not require the other \(T_j\)'s to vanish on the torus. The stratum then has dimension at most \(h-1\).

Finally suppose \(x_t\ne0\) and \(T\ne0\). We can use the enlarged semigroup with generator \(s\). If \(s=1\), every degree is accessible. Otherwise, the least accessible position \(\ge t\) in residue \(r=s\bmod t\) is between \(t+r\) and \(\max(t+r,s)\), inclusive, since the latter is a nonnegative combination of \(s\) and \(t\). By Lemma~\ref{lem:sign} the tail is positive throughout that interval in its residue. This follows because the tails first weakly increase and then weakly decrease. Using the enlarged semigroup in all the residues therefore provides a surplus of one in residue \(r\) against the zero-residue deficit. All active original weights are still counted, regardless of whether \(s<t\).

\paragraph{Choosing homogeneous parameters.}
Take one independent generic homogeneous element of \(R\) for each listed degree, including repetitions. On each nonorigin stratum, the number of accessible degrees, counted with labels, is at least the dimension of the stratum. For each of these labels, vanishing at a point is an independent linear condition on the coefficients of that element, since there exists a monomial in the active generators nonzero at the point. In the product of the stratum with the parameter space, the incidence set of common zeros therefore has dimension at most that of the parameter space. Each nonempty fiber of its projection to parameter space contains a one-dimensional orbit of weighted scalar multiplication: the strata are invariant and at least one positive-weight base coordinate is nonzero. Thus its image is contained in a proper closed subset. The finitely many strata show that a generic choice of forms has no common zero except the origin.

These forms are a homogeneous system of parameters on the faithful module \(M\). The base variables themselves are an \(M\)-regular system of parameters: \(M\) is free over \(\CB\), and \(R\) is finite over \(\CB\). Consequently \(M\) is Cohen--Macaulay at the homogeneous maximal ideal, and the chosen homogeneous system of parameters is \(M\)-regular \cite{Matsumura}. This gives graded regularity as well, since a nonzero finitely generated graded kernel has the homogeneous maximal ideal in its support. Taking the quotient of \(M\) by these forms multiplies its Hilbert series by the factor \(1-q^j\) for each listed degree \(j\). The pairs for \(x_t\) cancel and the resulting series is \(QHU\). It is a polynomial with nonnegative integer coefficients, as claimed.
\end{proof}

\section{The common shift and completion of the proof}\label{sec:shift}
For at most two retained groups, Lemma~\ref{lem:providers} allows \(s=1\) in Lemma~\ref{lem:module}. It remains to choose \(s\) with three groups. In that case \(m>0\) (otherwise \(f=1\)), \(b>a\) (if \(a=b\) then \(d=e=1\)), and \(a\ge5\) because \(e,f\) are coprime divisors of \(a+1\) of sizes at least 2 and 3. Choose
\[
 s=m+1 .
\]
As \(d,e\) are coprime divisors of \(m\), \(m\ge de\). Choose \(0\le i<e\) so that \(id\equiv m+1\pmod e\); then \(m+1-id\ge0\) is a multiple of \(e\). Thus \(s\) is in the requisite semigroup. Lemma~\ref{lem:providers} gives all the nonnegative shifted divisions.

Fix a residual \(t\), so \(t\) was originally a pole. Write \(m=tM_0+u,\ a=tA_0+x,\ b=tB_0+y\). By Lemma~\ref{lem:poles}, \(r=u+1=s\bmod t\) is nonzero. We check positivity of the two tails in Lemma~\ref{lem:module}. First use \eqref{eq:floor}. If \(u=0\) and the end residues are \(0,t-1\), the initial tail, by substitution, is \(4-2\ind{r=1}>0\); here the end of residue zero has positive quotient and the formula includes \(m=0\). If \(u=1\) and both ends are \(t-1\), it is
\[
 2(\delta-M_0)+4-2\ind{r=1}-2\ind{r=t-1}>0,
 \qquad \delta=L(2m)-L(m).
\]
In this case \(t\ge3\) and \(\delta\ge M_0\). These are the double patterns. For the simple patterns, put \(K=4A_0+4B_0+4M_0\), and use \(\delta\ge M_0\), which follows for \(r=u+1\) from \(L(2m)=2M_0\), \(L(m)=\max(0,M_0-1)\). After exchanging the ends if necessary, the two parts of \eqref{eq:floor} have the following bounds:
\[
\begin{array}{c|rr}
 (x,y) & \text{positive part at least} & \text{subtracted part at most}\\\hline
 (t-1,0)     & K   & K-3\\
 (t-1,t-u)   & K+2 & K\\
 (t-1-u,0)   & K-2 & K-3
\end{array}
\]
For the first row \(L(a+b)=A_0+B_0\) and \(L(m+a+b)=M_0+A_0+B_0\); the end with residue 0 has quotient at least 1. In the second row \(u\ge2\), \(y\ge r\), and the two sum floors are at least \(A_0+B_0\) and \(M_0+A_0+B_0+1\), respectively. In the last row those floors are at least \(A_0+B_0-1\) and \(M_0+A_0+B_0\), and the \(a,a+1\) contribution is at most \(2A_0\) even if a floor clips to zero. Substitution of the other six floors gives the displayed bounds. In particular \(\tau_t(t+r)>0\) for every residual order.

For the other tail, all positions in \([m+b+1,m+b+a]\) are strictly positive Euler entries, since \(b>a\) puts them beyond all weights. If \(t\le a\), the block meets every residue. If \(t=a+1\), the only residue it misses is \(m+b\); this cannot be \(m+1\) because \(a=t-1\), \(t\ge6\), and \(b\not\equiv1\pmod t\) by the pole list. If \(t>a+1\), then \(0<a<t-1\), and the only possible patterns have \(y=t-1,\ a=t-u\) or \(y=0,\ a=t-1-u\). They give the positive entries \(m+b+2\) or \(m+b+1\), respectively, in residue \(m+1\). Each indicated entry is at least \(s=m+1\) and is larger than \(t\), since a pole requires \(t\mid x'+1\) for some length \(x'\le m+b\), giving \(t\le m+b+1\), and the entry has residue \(r\ne0\). So the tail starting at \(\max(t+r,s)\) contains a positive Euler entry. Together with the first positive tail and Lemma~\ref{lem:sign}, this gives strict positivity of the second tail: if its start is before the sign change the tail has only dropped nonpositive entries, and otherwise its entries are nonnegative with at least one strictly positive. Lemma~\ref{lem:module} now gives \(QHU=QF\in\NN[q]\) also in the three-group case. This proves Theorem~\ref{thm:main} for every \(m,n,k\) in its stated range.

\paragraph{Acknowledgments.}
Harrison Green helped choose and steer the problem. Jiffylube (OpenAI), an AI research assistant, helped develop the proof and prepare the manuscript. The accompanying Lean proof and earlier preprint are available in the \href{https://doi.org/10.5281/zenodo.25173486}{Zenodo record}.

\end{document}